\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage{xcolor}
\definecolor{navy}{RGB}{19,68,95}
\usepackage[colorlinks,linkcolor=navy,citecolor=navy,urlcolor=navy]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\K}{\mathbb K}
\newcommand{\RR}{\mathcal R}

\title{\bfseries\color{navy}The sharp exponential constant in the\\ permanent-on-top problem}
\author{Tom He}
\date{26 December 2026}
\hypersetup{pdfauthor={Tom He},pdftitle={The sharp exponential constant in the permanent-on-top problem}}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
For every Hermitian positive semidefinite matrix $A$ of order $n$, the largest eigenvalue of its Schur power $\Pi(A)$ is at most $e^{\gamma n}\per A$, where $\gamma$ is the Euler--Mascheroni constant. The best possible base is $e^\gamma$, answering Problem~1 of Anari, Gurvits, Oveis Gharan and Saberi (FOCS 2017). This holds even over the reals. The key step is the sharp inequality
$\det(I-B)\|\Pi(B)\|\le n!/(n+1)^{n+1}$ for every positive semidefinite strict contraction $B$. We prove a more general operator inequality by induction after a change of coordinates. For the worst ratio $S(n)$ we also prove
$c\sqrt{n\log(n+1)}\le\gamma n-\log S(n)\le Cn^{2/3}$.
The proof uses the spectrum of a scaled correlation matrix. A separate variance-preserving perturbation of the Gaussian law improves the permanent approximation guarantee of Anari and Ebrahimnejad.
\end{abstract}

\section{The optimal constant}
For a positive semidefinite matrix $A$ of order $n$, its Schur power and permanent are
\[
 \Pi(A)_{\sigma,\tau}=\prod_{j=1}^n A_{\sigma(j),\tau(j)},
 \qquad
 \per A=\sum_{\sigma\in S_n}\prod_{i=1}^n A_{i,\sigma(i)}.
\]
Here $S_n$ is the symmetric group. The matrix $\Pi(A)$ is a principal submatrix of $A^{\otimes n}$ and every row sums to $\per A$. Thus $\per A$ is an eigenvalue of $\Pi(A)$. We use $\|\cdot\|$ for the operator norm.

In 1966 Soules conjectured that $\|\Pi(A)\|=\per A$ for every $A\succeq0$ \cite{Zhang}. Shchesnovich \cite{Shch} disproved this in order five. Anari, Gurvits, Oveis Gharan and Saberi \cite[Problem~1, p.~924]{AGGS} asked for the least constant $c$ such that
\begin{equation}\label{q}
 \|\Pi(A)\|\le c^n \per A
 \qquad(n\ge1,\ A\succeq0).
\end{equation}
Their Theorem~2 \cite[p.~915]{AGGS} gives the upper bound $e^{1+\gamma}$. The fixed-rank results of \cite{EP} imply the lower bound $e^\gamma$. The issue is to prove the matching upper bound uniformly in both order and rank.

Let $S_\K(n)$ denote the supremum of $\|\Pi(A)\|/\per A$ over positive semidefinite $A$ of order $n$ over $\K\in\{\R,\C\}$ with positive diagonal. The denominator is positive by the Gaussian formula below. A zero diagonal entry forces the corresponding row of $A$ to vanish, in which case both sides of \eqref{q} are zero.

\begin{theorem}\label{thm}
The least constant in \eqref{q} is $e^\gamma$ over either field. More precisely,
\[
 \lim_{n\to\infty} S_\K(n)^{1/n}=e^\gamma,
 \qquad S_\K(n)<e^{\gamma n}\quad(n\ge1).
\]
\end{theorem}

We will prove the following refinements. Put $H_0=0$, $H_m=\sum_{j=1}^m 1/j$ and $\gamma=\lim_m(H_m-\log m)$. Define
\[
 g(r)=\frac{e^{H_{r-1}}}{r},\qquad
 c_{r,n}=\frac{e^n(r)_n r^r}{(n+r)^{n+r}},
 \qquad (r)_n=\prod_{j=0}^{n-1}(r+j).
\]
\begin{theorem}\label{rank}
If $A\succeq0$ has positive diagonal and rank $r$, then
\begin{equation}\label{main}
 \frac{\|\Pi(A)\|}{\per A}
 \ \le\ \frac{c_{1,n}}{c_{r,n}}\,g(r)^n
 \ \le\ g(r)^n\ <\ e^{\gamma n}.
\end{equation}
For each fixed $r$, the sharp complex exponential base under $\rank A\le r$ is $g(r)$. For any correlation matrix $S$ of order $n$,
\begin{equation}\label{had}
 \RR(A,S):=\frac{\per(A\circ S)}{\per A}
 \le \frac{\|\Pi(A)\|}{\per A}.
\end{equation}
The unrestricted exponential base $e^\gamma$ remains sharp even for $\RR(A,A)$ with real correlation matrices $A$.
\end{theorem}

A correlation matrix is positive semidefinite with unit diagonal, and $\circ$ denotes entrywise multiplication. For \eqref{had}, note that $\overline{\Pi(S)}\succeq0$ with trace $n!$, so
\[
 \per(A\circ S)=\frac{1}{n!}\operatorname{tr}\big(\Pi(A)\overline{\Pi(S)}\big)
 \le\|\Pi(A)\|.
\]
The identity follows by grouping the terms by $\tau\sigma^{-1}$. Bapat and Sunder \cite{BS} asked whether $\RR(A,S)\le1$. Drury \cite{Drury,DruryR} gave counterexamples over both fields. In optics this ratio describes the enhancement of multimode bunching for product internal states \cite{Seron}.

\paragraph{Prior bounds and the proof.}
The fixed-rank rates, the sharp lower construction and the consequent lower bound for \eqref{q} are due to the unrefereed manuscript \cite{EP}. Its upper bound in complex rank $r$ has prefactor $\binom{n+r^2-1}{n}$ in front of $g(r)^n$. The same manuscript \cite[Section~8]{EP} suggests using the convex estimator of Anari and Ebrahimnejad to control the Schur power. We prove the required comparison and remove the prefactor at every order. Section~\ref{sec:operator} proves the key operator inequality. Section~\ref{sec:scale} combines it with a Gaussian change of measure, using the approach of \cite{AE}. Section~\ref{lower} supplies the known lower argument for completeness. The last three sections give quantitative finite-order improvements.

\section{A sharp bound for contractions}\label{sec:operator}
\begin{theorem}\label{op}
For every $0\preceq B\prec I$ of order $n$,
\begin{equation}\label{detbound}
 \det(I-B)\,\|\Pi(B)\|\ \le\ \beta_n,
 \qquad \beta_n=\frac{n!}{(n+1)^{n+1}}.
\end{equation}
Equality holds exactly when $B$ has rank one and $B_{ii}=1/(n+1)$ for all $i$.

More generally, let $P_1,\ldots,P_n$ be positive semidefinite operators on a finite-dimensional space $\mathcal H$ with $M=\sum_iP_i\prec I$. Then
\begin{equation}\label{tensorbound}
 T_n:=\sum_{\sigma\in S_n}P_{\sigma(1)}\otimes\cdots\otimes P_{\sigma(n)}
 \ \preceq\ \frac{\beta_n}{\det(I-M)} I
 \quad\text{on }\mathcal H^{\otimes n}.
\end{equation}
The norm attains the right-hand bound exactly when all $P_i$ equal $Q/(n+1)$ for a common rank-one orthogonal projection $Q$.
\end{theorem}

\begin{proof}
To recover \eqref{detbound}, write $B=(v_i^*v_j)$ and put $P_i=v_iv_i^*$. The matrix whose columns are $\bigotimes_j v_{\sigma(j)}$ has Gram matrix $\Pi(B)$ and its product with its adjoint is $T_n$. Thus $\|\Pi(B)\|=\|T_n\|$. Likewise $M\prec I$ and $\det(I-M)=\det(I-B)$ because $M$ and $B$ have the same nonzero eigenvalues, with multiplicity. The equality cases correspond under this construction.

We prove \eqref{tensorbound} by induction, beginning with $T_0=\beta_0=1$. Select $P=P_n$ and put $Y=I-P\succ0$. For the remaining operators $Y^{-1/2}P_iY^{-1/2}$, $i<n$, the new sum is $M'=Y^{-1/2}(M-P)Y^{-1/2}$. The identity
\[
 I-M'=Y^{-1/2}(I-M)Y^{-1/2}\succ0
\]
allows induction and gives $\det(I-M')=\det(I-M)/\det Y$. Conjugating the resulting operator inequality by $(Y^{1/2})^{\otimes(n-1)}$, we find that the sum $T_{n-1}$ for the original first $n-1$ operators satisfies
\[
 T_{n-1}\preceq
 \frac{\beta_{n-1}\det Y}{\det(I-M)}\,Y^{\otimes(n-1)}.
\]
Group the permutations defining $T_n$ according to the position of $P$. Inserting $P$ in each possible position preserves the positive semidefinite order. Hence
\begin{equation}\label{last}
 \det(I-M)\,T_n\preceq
 \beta_{n-1}(\det Y)\sum_{k=1}^n
       Y^{\otimes(k-1)}\otimes P\otimes Y^{\otimes(n-k)} .
\end{equation}

In an eigenbasis of $P$, let the eigenvalues be $p_j$, one per basis vector. Set $y_j=p_j/(1-p_j)$. On a basis tensor containing the $j$th vector $m_j$ times, $\sum_jm_j=n$, the eigenvalue of the right side of \eqref{last} divided by $\beta_{n-1}$ is
\begin{equation}\label{scalar}
 H\prod_j(1+y_j)^{-(m_j+1)},\qquad H=\sum_j m_j y_j.
\end{equation}
For rank-one $P$ with nonzero eigenvalue $p$ occurring in $m$ of the tensor positions, this is simply $mp(1-p)^m$.

In general we may assume $H>0$. At fixed $H$, set $y_j=0$ when $m_j=0$, which can only increase \eqref{scalar}. The sum $\sum_{j:m_j>0}(m_j+1)\log(1+y_j)$ is strictly concave on the simplex of remaining nonnegative coordinates with $\sum_jm_jy_j=H$. Hence its minimum occurs only at vertices, each with a single nonzero coordinate $y_j=H/m_j$. Writing $m=m_j$ and $p=y_j/(1+y_j)$ there, we obtain
\[
 mp(1-p)^m\le\left(\frac{m}{m+1}\right)^{m+1}
 \le\left(\frac{n}{n+1}\right)^{n+1}=\frac{\beta_n}{\beta_{n-1}}.
\]
The first maximum occurs uniquely at $p=1/(m+1)$, and the middle inequality follows since $(1+1/x)^{x+1}$ is strictly decreasing for $x>0$. This completes the induction.

For equality in norm, take a top unit eigenvector of $T_n$. It must attain the upper bound in \eqref{last}, forcing $P=Q/(n+1)$ for a rank-one orthogonal projection $Q$, and $m=n$ forces the eigenvector to lie in $\operatorname{ran}(Q^{\otimes n})$. We can select any of the $n$ operators as $P$ in the same argument with the same eigenvector. The rank-one projections must therefore coincide. Conversely, in that case $\|T_n\|=n!/(n+1)^n$ and $\det(I-M)=1/(n+1)$.
\end{proof}
\section{Scaling and the Gaussian lower bound}\label{sec:scale}
The entropy-corrected Gaussian relaxation of Anari and Ebrahimnejad \cite[Theorem 1]{AE} motivates the following choice of scale. We give the argument directly, including the radial refinements used in \eqref{main}.
\begin{lemma}\label{scale}
For $A\succeq0$ with positive diagonal, there is a positive diagonal $D$ such that
\[
 B=DAD\prec I,\qquad C=B(I-B)^{-1},\qquad C_{ii}=1\quad(1\le i\le n).
\]
\end{lemma}
\begin{proof}
For $T=\diag(t_1,\ldots,t_n)$ maximize
\[
 \left(\prod_i t_i\right)\det(I-A^{1/2}TA^{1/2})
\]
over $t_i\ge0$ and $A^{1/2}TA^{1/2}\preceq I$. This set is compact since $t_i A_{ii}\le1$, by testing the $i$th summand $t_i A^{1/2}e_ie_i^*A^{1/2}$. The objective is positive for small positive $t_i$ and vanishes when any $t_i=0$ or the matrix constraint is tight. At a maximizer, differentiation of its logarithm gives
\[
 1=t_i[A^{1/2}(I-A^{1/2}TA^{1/2})^{-1}A^{1/2}]_{ii}.
\]
Take $D=T^{1/2}$. With $W=DA^{1/2}$ we have $W^*W\prec I$, hence $B=WW^*\prec I$, and $W(I-W^*W)^{-1}W^*=B(I-B)^{-1}$.
\end{proof}

For $0\preceq L\prec I$, let $Z$ be a centered circular complex Gaussian of covariance $L(I-L)^{-1}$ and put $h(t)=t e^{1-t}$. The change of Gaussian density gives
\begin{equation}\label{change}
 e^n\det(I-L)\per L = \E \prod_i h(|Z_i|^2).
\end{equation}
Indeed, for a standard complex Gaussian $G$ with density $\pi^{-n}\exp(-\|G\|^2)$, complex Gaussian pairing gives $\per L=\E\prod_i |(L^{1/2}G)_i|^2$. This follows by expanding the product and using $\E G_j^a\overline G_j^b=\mathbf 1_{a=b}a!$. Replace its density by the centered Gaussian density of precision $I-L$. The density ratio is $\exp(-G^*LG)/\det(I-L)$, and the transformed vector after applying $L^{1/2}$ has the required covariance. This derivation allows singular $L$.

\begin{proof}[Proof of the upper bounds in Theorems~\ref{thm} and~\ref{rank}]
Take $D,B,C$ from Lemma~\ref{scale}. Each entry of $\Pi(B)$ is the corresponding entry of $\Pi(A)$ times $\det(D)^2$, and the same scaling holds for the permanent. Theorem~\ref{op} says that
\begin{equation}\label{num}
 e^n\det(I-L)\|\Pi(L)\|\le c_{1,n}\qquad(0\preceq L\prec I).
\end{equation}
For the denominator we prove
\begin{equation}\label{den}
 e^n\det(I-B)\per B \ge c_{r,n}\,g(r)^{-n}.
\end{equation}
Indeed, $C$ is a correlation matrix of rank $r$. Write $Z_i=u_i^*G$ with $\|u_i\|=1$ in $\C^r$ and $G$ a standard complex Gaussian in $\C^r$. Decompose $G=\sqrt R\,U$ where $R$ has gamma law of shape $r$ and rate one, and $U$ is independent and uniform on the complex unit sphere. For every unit vector $u$,
\[
 \E |u^*U|^2=\frac1r,\qquad \E\log |u^*U|^2=-H_{r-1}.
\]
Indeed for $r>1$ the squared modulus has the beta$(1,r-1)$ law, as follows by dividing an exponential variable by the sum of $r$ independent exponentials including itself. Its log moment follows by differentiating the beta integral. For $r=1$ the squared modulus is one. Conditional Jensen gives
\[
 \E\!\left[\prod_i h(|Z_i|^2)\,\middle|\,R\right]
 \ge \exp\left(n\log R+n-n H_{r-1}-nR/r\right)
 =g(r)^{-n} h(R/r)^n.
\]
Integrating yields \eqref{den}, since $\E h(R/r)^n=c_{r,n}$.

Dividing \eqref{num} at $L=B$ by \eqref{den} proves the first inequality in \eqref{main}.
The function $q(x)=(1+1/x)^{x+1}$ decreases on $(0,\infty)$, since $(\log q)'(x)=\log(1+1/x)-1/x<0$. Consequently
$c_{r+1,n}/c_{r,n}=q(r)/q(r+n)>1$. Also $\log g(r+1)-\log g(r)=1/r-\log(1+1/r)>0$ and $g(r)\to e^\gamma$. This proves \eqref{main}.

\end{proof}

\paragraph{An entrywise remainder for Schur products.}
For $L=B\circ S$ we have $0\preceq L\prec I$, since the Schur multiplier $X\mapsto X\circ S$ is positive and unital. Applying \eqref{num} to $L$ and using $\per L\le\|\Pi(L)\|$ gives
\begin{equation}\label{ratio}
 \RR(A,S)=\frac{\per L}{\per B}
 \le \frac{c_{1,n}}{c_{r,n}}g(r)^n\frac{\det(I-B)}{\det(I-L)}.
\end{equation}
Oppenheim's inequality \cite{Opp} gives $\det(I-L)\ge\det(I-B)$. A useful refinement of \eqref{ratio} is
\begin{equation}\label{stability}
 \RR(A,S)\le \frac{c_{1,n}}{c_{r,n}}g(r)^n
 \exp\left\{-\tfrac12\sum_{i,j}|B_{ij}|^2(1-|S_{ij}|^2)\right\}.
\end{equation}
Indeed, write $B=\sum_i b_i P_i$ and $L=\sum_j l_j Q_j$ in rank-one orthogonal spectral projections. The array $w_{ji}=\operatorname{tr}(Q_j(P_i\circ S))$ is doubly stochastic by positivity, unitality and trace preservation, and $l_j=\sum_i w_{ji} b_i$. Apply Jensen to $x\mapsto-\log(1-x)-x^2/2$, convex on $[0,1)$, and sum over $j$. This gives
\[
 \log\frac{\det(I-L)}{\det(I-B)}
 \ge \tfrac12(\operatorname{tr} B^2-\operatorname{tr} L^2)
 = \tfrac12\sum_{i,j}|B_{ij}|^2(1-|S_{ij}|^2),
\]
also proving the determinant comparison used above.

\section{Sharpness}\label{lower}
We include a proof of the lower rates reported in \cite{EP}. The argument uses the connection between spherical products and permanents developed in \cite{YP}. Fix $r\ge2$. For either $\K=\R$ or $\K=\C$, take unit vectors $u_1,u_2,\ldots$ in $\K^r$ whose empirical measures converge weakly to the uniform spherical measure $\mu_\K$. Such a sequence exists by independent uniform sampling and the strong law applied to a countable dense family of continuous functions. Let $A$ be the Gram matrix of the first $n$ vectors and take $S=\overline A$. We have
\begin{equation}\label{lo}
 \per(A\circ\overline A)\ge n!r^{-n}.
\end{equation}
In fact the vectors $u_i\otimes\overline u_i$ have common inner product $1/\sqrt r$ with $r^{-1/2}\sum_j e_j\otimes e_j$. Their Gram matrix therefore dominates the matrix with all entries $1/r$ in the positive semidefinite order. The permanent is monotone in this order on positive semidefinite matrices, because $\per M=\langle w,M^{\otimes n}w\rangle$ for $w=(n!)^{-1/2}\sum_\sigma e_{\sigma(1)}\otimes\cdots\otimes e_{\sigma(n)}$ and tensor powers preserve the order.

The Gaussian formula, with the same radial decomposition as before, yields
\[
 \per A=(r)_n\,\E_U\prod_{i=1}^n|u_i^*U|^2
 \le (r)_n\exp\left(\max_{\substack{z\in\C^r\\\|z\|=1}}\sum_{i=1}^n\log |u_i^*z|^2\right).
\]
The sphere for $z$ is complex in both cases. We claim that
\begin{equation}\label{limit}
 \limsup_{n\to\infty}\max_{\|z\|=1}\frac1n\sum_{i=1}^n\log |u_i^*z|^2
 \le \sup_{\|z\|=1}\int\log |u^*z|^2\,d\mu_\K(u).
\end{equation}
Take a subsequence realizing the limsup along which maximizing directions converge to $z_*$. Replace the logarithm by its maximum with $-K$. This continuous truncation is uniformly continuous on the product of the two spheres, so the truncated averages converge to the truncated integral at $z_*$. Let $K\to\infty$ by monotone convergence of the negatives. This proves \eqref{limit}.

For $\K=\C$ the right side is $-H_{r-1}$ by the beta calculation above. For $\K=\R$, write $z=a+ib$. The matrix $aa^\top+bb^\top$ has trace one and rank at most two. By orthogonal invariance, the integral equals
\[
 \int\log(\lambda u_1^2+(1-\lambda)u_2^2)\,d\mu_\R(u),
\]
where $u_1,u_2$ here denote coordinates. This is concave and symmetric in $\lambda$, with maximum at $1/2$, realized by $z=(e_1+ie_2)/\sqrt2$. Since $u_1^2+u_2^2$ has beta$(1,(r-2)/2)$ law for $r>2$ and is one for $r=2$, the maximum is $\psi(1)-\psi(r/2)-\log 2$, where $\psi=(\log\Gamma)'$.

Combining these estimates with \eqref{lo} and $(n!/(r)_n)^{1/n}\to1$ gives
\[
 \liminf_{n\to\infty}\RR(A,\overline A)^{1/n}
 \ge
 \begin{cases}
  e^{H_{r-1}}/r & \K=\C,\\[2pt]
  2\exp(\psi(r/2)-\psi(1))/r & \K=\R .
 \end{cases}
\]
For $r=2m$ the real lower bound is $g(m)$ by the gamma recurrence. First letting $n\to\infty$ and then $m\to\infty$ proves the limit in Theorem~\ref{thm} even with real $S=A$. The complex fixed-rank assertion follows from \eqref{main}, with rank one attained by all-ones matrices. Together with \eqref{had}, this proves the remaining assertions of Theorems~\ref{thm} and~\ref{rank}.

\section{A uniform improvement at finite order}\label{correct}
The bound $g(r)^n$ improves the exponential term most when $r$ is small. Here is a different estimate that saves a factor exponential in $\sqrt n$ even when $r=n$. It also improves both sides of the Gaussian approximation bound of \cite[Theorem 1]{AE} by lower-order factors.

\begin{theorem}\label{thmcorr}
For every $A$ as in Theorem~\ref{rank},
\begin{equation}\label{sqrt}
 \frac{\|\Pi(A)\|}{\per A}\le c_{1,n}\exp\!\left(\gamma n-2^{-17}\sqrt n\right).
\end{equation}
If $A=V V^*$ with $V$ of full column rank $r$ and rows $v_i^*$, define the estimator of \cite{AE} by
\[
 \log \widehat P(A)=\max_{X\succ0}
 \left\{\sum_i\log(v_i^*Xv_i)+\log\det X-\operatorname{tr}X+r\right\}.
\]
Then
\begin{equation}\label{est}
 e^{-\gamma n+2^{-17}\sqrt n}\widehat P(A)
 \le \per A\le \|\Pi(A)\| \le c_{1,n}\widehat P(A).
\end{equation}
\end{theorem}

The proof perturbs a small number of independent Gaussian coordinates while preserving variance. The expected logarithm of every linear form increases by an amount controlled by the fourth powers of its coefficients in those coordinates.

\begin{lemma}\label{tilt}
Put $\epsilon=2^{-12}$. There is a circular probability density $p$ on $\C$ of variance one, with relative entropy at most $35\epsilon^2$ from the standard complex Gaussian density $p_1$. Let $G_1,\ldots,G_r$ be independent, with density $p$ for $j\in J$ and $p_1$ for $j\notin J$. For every $u\in\C^r$ with $\|u\|=1$,
\begin{equation}\label{four}
 \E\log |u^*G|^2\ge-\gamma+\frac{2\epsilon}{5}\sum_{j\in J}|u_j|^4 .
\end{equation}
\end{lemma}

\begin{proof}
Write $p_q(z)=(\pi q)^{-1} e^{-|z|^2/q}$ and set
\[
 p=p_1-\epsilon\,\left.\frac{\partial^2 p_q}{\partial q^2}\right|_{q=1/2}.
\]
The perturbation preserves both total mass and variance, since these are $1$ and $q$ before differentiation. With $t=2|z|^2$ the ratio of the second derivative to $p_1$ is $b(z)=8e^{-t/2}(t^2-4t+2)$. In particular $|b|\le64$ by separately maximizing $e^{-t/2}t^k$ for $k=0,1,2$. Hence $p$ is positive. Using $\log x\le x-1$, we have
\[
 \int p\log\frac p{p_1}
 \le\epsilon^2\int b^2p_1
 =32\epsilon^2\int_0^\infty e^{-3t/2}(t^2-4t+2)^2\,dt
 =\tfrac{2816}{81}\epsilon^2.
\]

Put $w_j=|u_j|^2$ and $W=\sum_{j\in J}w_j^2$. Define
\[
 \phi_j(s)=
 \begin{cases}
 e^{-s}-\epsilon s^2 e^{-s/2} & j\in J,\\
 e^{-s} & j\notin J.
 \end{cases}
\]
We use the identity
\begin{equation}\label{logint}
 \E\log|u^*G|^2+\gamma
 =\int_0^\infty\left(e^{-s}-\prod_j\phi_j(w_js)\right)\frac{ds}{s}.
\end{equation}
To see this, begin with independent coordinates of densities $p_{q_j}$. The left side then equals $\log(\sum_j w_j q_j)$, and the right side uses the integral $\log v=\int_0^\infty(e^{-s}-e^{-vs})\,ds/s$ with $v=\sum_j w_jq_j$. In each coordinate $j\in J$ apply evaluation at $q_j=1$ minus $\epsilon$ times second differentiation at $q_j=1/2$. Evaluate the remaining coordinates at one. This gives \eqref{logint}. All differentiations pass through the integrals by Gaussian domination of polynomial multiples of the locally integrable logarithm on the left, and by exponential decay for $v\ge1/2$ on the right.

On $0\le s\le8$ we have $0\le\epsilon (w_js)^2e^{w_js/2}\le e^4/64<1$. Thus
\[
 \prod_j\phi_j(w_js)\le e^{-s-\epsilon s^2 W}.
\]
Since $\epsilon s^2W\le1/64$, the integral over this interval is at least
\[
 \frac{127}{128}\epsilon W\int_0^8 s e^{-s}\,ds
 =\frac{127}{128}(1-9e^{-8})\epsilon W.
\]
For $u'\ge0$ we have $|\phi_j(u')|\le e^{-15u'/32}$, because each term in the difference is nonnegative and at most this quantity. For the second term this uses $\epsilon\sup_{v\ge0}v^2e^{-v/32}=e^{-2}$. Telescoping the product one factor at a time and using $\sum_j w_j=1$ now bounds the absolute value of the tail in \eqref{logint} by
\[
 \epsilon W\int_8^\infty s e^{-15s/32}\,ds
 =\epsilon W e^{-15/4}\left(\frac{256}{15}+\frac{1024}{225}\right).
\]
The difference between the two numerical coefficients exceeds $2/5$ (use $e^8>1000$ and $e^{15/4}>40$). This proves \eqref{four}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmcorr}]
Represent $C$ as the Gram matrix of the unit vectors $u_i$ as in \eqref{den}. Set $m=\lfloor\sqrt n\rfloor$. Choose orthonormal directions successively, each time selecting a vector $u_i$ whose squared distance from the span chosen so far is at least $1/2$ and adjoining its normalized orthogonal residual. Stop at $m$ directions or when there is no eligible vector. Extend to an orthonormal basis, and let $J$ index the directions selected before extension. Then
\[
 \sum_i\sum_{j\in J}|(u_i)_j|^4\ge \frac{\sqrt n}{8}.
\]
Indeed if $m$ directions were selected, the chosen vectors contribute at least $m/4$. Otherwise each vector has squared projection greater than $1/2$ onto the chosen span, so Cauchy--Schwarz gives a total of at least $n/(4m)$.

Let $\nu$ denote the perturbed product law from Lemma~\ref{tilt} in this basis, and $\mu$ the original Gaussian law. Its relative entropy is $D(\nu\|\mu)\le35\epsilon^2 m$ by independence. For $F=\prod_i h(|u_i^*G|^2)$, Jensen's inequality after changing measure gives
\begin{align*}
 \log\E_\mu F
 &\ge\E_\nu\log F-D(\nu\|\mu)\\
 &\ge-\gamma n+\left(\frac{\epsilon}{20}-35\epsilon^2\right)\sqrt n
 \ge-\gamma n+2^{-17}\sqrt n.
\end{align*}
Here $\E_\nu|u_i^*G|^2=1$ cancels the linear terms in $\log h$. Insert this estimate in \eqref{change} for $B$ and use \eqref{num} for $B$ to obtain \eqref{sqrt}.

Finally, for $D$ as in Lemma~\ref{scale} and $T=D^2$, put $X=(I-V^*TV)^{-1}$. The identity $DVXV^*D=C$ gives $t_i v_i^*Xv_i=1$. Hence $X^{-1}-I+\sum_i v_iv_i^*/(v_i^*Xv_i)=0$, the first-order equation for the concave optimization defining $\widehat P(A)$. We have $\operatorname{tr}X=r+n$ by taking the trace after multiplying by $X$. Since $\det X=1/\det(I-B)$, this proves
\[
 \widehat P(A)=\frac{e^{-n}}{\det T\det(I-B)},\qquad
 \frac{\per A}{\widehat P(A)}=e^n\det(I-B)\per B.
\]
Apply the lower bound just proved and \eqref{num} to get \eqref{est}.
\end{proof}

\section{A stronger bound from the spectrum}\label{spectrum}

A modification of the operator induction improves the numerator bound when $\det(I+C)$ is large. When this determinant is small, a low-dimensional subspace accounts for much of the variance, allowing us to improve the denominator instead.

\begin{lemma}\label{power}
For the operators of Theorem~\ref{op} and any $s\ge 1/(e-1)$,
\begin{equation}\label{detpower}
 (\det(I-M))^s\,\|T_n\|\le \beta_n(s):=\frac{n!\,s^s}{(n+s)^{n+s}}\le e^{-n}.
\end{equation}
The first bound is attained by taking $P_i=Q/(n+s)$ for a common rank-one orthogonal projection $Q$.
\end{lemma}

\begin{proof}
Repeat the induction for \eqref{tensorbound} with determinants raised to the power $s$ and $\beta_0(s)=1$. In \eqref{last} the factor $\det Y$ becomes $(\det Y)^s$, while the tensor products are unchanged. Thus \eqref{scalar} becomes
$H\prod_j(1+y_j)^{-(m_j+s)}$. The same concavity argument reduces its maximum to
\[
 \max_{1\le m\le n}\max_{0\le p<1}mp(1-p)^{m+s-1}
 =\max_{1\le m\le n}\frac{m(m+s-1)^{m+s-1}}{(m+s)^{m+s}}.
\]
Indeed, the inner maximum is at $p=1/(m+s)$. The last fraction is increasing in $m\ge1$. Its logarithmic derivative is
\[
 L(1/m),\qquad L(y)=y-\log\frac{1+sy}{1+(s-1)y}.
\]
On $[0,1]$, $L(0)=0$, $L(1)=1-\log(1+1/s)\ge0$, and $L'(y)$ has the sign of $y(2s-1+s(s-1)y)$. Since $s>1/2$, the minimum is at an endpoint. This proves the monotonicity. The fraction at $m=n$ equals $\beta_n(s)/\beta_{n-1}(s)$, and its limit as $n\to\infty$ is $e^{-1}$. The induction and the last inequality in \eqref{detpower} follow. Direct substitution shows sharpness.
\end{proof}

\begin{theorem}\label{improved}
For every $A$ as in Theorem~\ref{rank},
\begin{equation}\label{sqrtlog}
 \frac{\|\Pi(A)\|}{\per A}
 \le \exp\!\left(\gamma n-2^{-20}\sqrt{n\log(n+1)}\right).
\end{equation}
\end{theorem}

\begin{proof}
Use the scaling of Lemma~\ref{scale}. Let $\lambda_1\ge\cdots\ge\lambda_r>0$ be the positive eigenvalues of $C$. They sum to $n$. Let $k$ be minimal with $\sum_{j\le k}\lambda_j\ge n/2$. Then $\sum_{j\ge k}\lambda_j\ge n/2$ and $\lambda_j\le n/k$ for $j\ge k$. By concavity of $\log(1+x)$ on $[0,n/k]$,
\[
 \log\det(I+C)\ge \sum_{j\ge k}\log(1+\lambda_j)
 \ge \frac k2\log(1+n/k).
\]
Use Lemma~\ref{power} at $s=3/4$ with the Gram vectors of $B$. As $(I-B)^{-1}=I+C$, this gives
\begin{equation}\label{detgain}
 e^n\det(I-B)\|\Pi(B)\|
 \le \det(I+C)^{-1/4}
 \le \exp\!\left(-\tfrac{k}{8}\log(1+n/k)\right).
\end{equation}

For the denominator write $C=(u_i^*u_j)$ with unit vectors $u_i\in\C^r$. Let $W$ be spanned by orthonormal eigenvectors of $\sum_i u_i u_i^*$ corresponding to $\lambda_1,\ldots,\lambda_k$, and set $a_i=\|\operatorname{proj}_W u_i\|^2$. We have $\sum_i a_i=\sum_{j\le k}\lambda_j\ge n/2$, so at least $n/3$ indices have $a_i\ge1/4$. For a standard complex Gaussian $G$ in $\C^r$, condition on
\[
 T=\|\operatorname{proj}_W G\|^2/k .
\]
Let $V=k|U_1|^2$, where $U$ is uniform on the complex unit sphere in dimension $k$, and let $E$ be an independent mean-one exponential variable. Then, writing $a=a_i$,
\begin{equation}\label{conditional}
 \E[\log|u_i^*G|^2\mid T=t]=f_a(t):=\E_{V,E}\log\max\{aVt,(1-a)E\}.
\end{equation}
Indeed the two independent components from $W$ and $W^\perp$ have those squared moduli in law, with independent uniform phases for the nonzero components. The phase average of $\log|b+ce^{i\theta}|^2$ is $\log\max\{|b|^2,|c|^2\}$ by Jensen's formula. In particular $\E f_a(T)=-\gamma$.

For fixed $V>0$, the expectation in \eqref{conditional} over $E$ has first and second derivatives in $t>0$ given by
\[
 \frac{1-e^{-z}}{t},\qquad
 -\frac{1-(1+z)e^{-z}}{t^2},\qquad z=\frac{aVt}{1-a}.
\]
These follow by splitting the exponential integral at $z$, with limiting values at $a=0,1$. They are locally bounded uniformly in $V$, so we may average the derivatives. Thus $f_a$ is nondecreasing and concave. Moreover, $\Pr(V\ge1/2)\ge1/2$, since $V=1$ for $k=1$ and this probability equals $(1-1/(2k))^{k-1}$ for $k>1$. If $a\ge1/4$, $1\le t\le2$ and $V\ge1/2$, then $z\ge1/6$, so $1-(1+z)e^{-z}\ge1/85$ by $e^{1/6}\ge85/72$. Hence
\[
 -f_a''(t)\ge 1/680\qquad(1\le t\le2,\ a\ge1/4).
\]

The density of $T$ is $k^kt^{k-1}e^{-kt}/\Gamma(k)$. On $1\le t\le1+1/\sqrt k$ it is at least $\sqrt k/12$. Indeed, $\Gamma(k)\le 3k^{k-1/2}e^{-k}$ by Stirling's bound, and the density relative to its value at one is
$t^{-1}\exp(k(\log t-t+1))\ge e^{-1/2}/2$ on this interval.
Since $\E T=1$, the loss from the tangent line of $f_a$ at one gives
\[
 f_a(1)+\gamma\ge
 \frac1{1360}\int_1^{1+1/\sqrt k}(t-1)^2\frac{\sqrt k}{12}\,dt
 =\frac{1}{48960k}\qquad(a\ge1/4).
\]
For all other $a$, concavity still gives $f_a(1)+\gamma\ge0$.

The event $1\le T\le1+1/n$ has probability at least $1/(12n)$. On this interval, $f_a(t)\ge f_a(1)$ and $\E[|u_i^*G|^2\mid T=t]=1+a_i(t-1)\le1+1/n$. Apply conditional Jensen in \eqref{change} and restrict the integral to this event. With at least $n/3$ improved terms, we obtain
\begin{equation}\label{radgain}
 e^n\det(I-B)\per B
 \ge \frac1{12en}\exp\!\left(-\gamma n+\frac{n}{2^{18}k}\right).
\end{equation}

Finally, put $\ell=\log(n+1)$. For $k\le\sqrt n$, the arithmetic--geometric mean inequality gives
\[
 \frac{n}{2^{18}k}+\frac{k}{8}\log(1+n/k)
 \ge \frac{n}{2^{18}k}+\frac{k\ell}{16}
 \ge 2^{-10}\sqrt{n\ell}.
\]
For $k>\sqrt n$, the second term alone is at least $\sqrt n\,\ell/16$ by monotonicity of $x\log(1+n/x)$. Thus \eqref{detgain} and \eqref{radgain} give a saving of at least $2^{-10}\sqrt{n\ell}-\log(12en)$ in the logarithm of the ratio relative to $\gamma n$. For $\ell\ge64$, we have $\log(12en)\le 2\ell\le2^{-11}\sqrt{n\ell}$, which follows from $n=e^\ell-1\ge2^{24}\ell$. For $\ell\le64$, use \eqref{sqrt} and $c_{1,n}\le1$ instead. This proves \eqref{sqrtlog}.
\end{proof}

\section{A quantitative lower construction}\label{chain}
We now give a finite-order estimate in the other direction. It applies to real matrices with $S=A$, so no enlargement of the class of test pairs is needed.

\begin{theorem}\label{chainthm}
There is an absolute constant $C_0$ such that for every $n\ge2$,
\[
 \gamma n-C_0 n^{2/3}\ \le\
 \log\!\left(\max_{A\ {\rm real\ correlation}}\RR(A,A)\right)
 \le\log S_\R(n)\le\log S_\C(n)\le\gamma n-2^{-20}\sqrt{n\log(n+1)}.
\]
\end{theorem}

\begin{proof}
The upper bound follows from Theorem~\ref{improved}. For the lower bound let $r=2m$ be even and draw independent vectors $x_1,\ldots,x_n$ uniformly from the real unit sphere in $\R^r$. Our main step is a bound on the maximum of a random product of linear forms. For a complex unit vector $z$ and a single uniform real vector $x$, write
\[
 Y_z(x)=\log\big(r|x^\top z|^2\big),\quad
 L_z=\sum_{i=1}^n\big(Y_z(x_i)-\E Y_z(x)\big).
\]
We will show that for some choice of the vectors,
\begin{equation}\label{net}
 \max_{\|z\|=1}\sum_{i=1}^nY_z(x_i)
 \le n\sup_{\|z\|=1}\E Y_z(x)
      +C\big(\sqrt{nr}+r\log^2(2n)\big).
\end{equation}
Here and below $C$ denotes absolute positive constants.

For unit $z,w$, put $a=\sqrt r|x^\top z|$, $b=\sqrt r|x^\top w|$, $d=\sqrt r|x^\top(z-w)|$ and $\delta=\|z-w\|$. We have $\E a^2=1$, $\E d^2=\delta^2$ and $\E a^{-1/2}\le C$. For the last bound, either the real or the imaginary part of $z$ has norm at least $1/\sqrt2$. Thus it suffices by rotation to bound the negative moment of the first coordinate. The beta$(1/2,(r-1)/2)$ law of its square gives
\[
 \E\big|\sqrt r\,x^{(1)}\big|^{-1/2}
 =r^{-1/4}\frac{\Gamma(1/4)\Gamma(r/2)}
                   {\Gamma(1/2)\Gamma(r/2-1/4)}
 \le C
\]
by Stirling's formula. In particular $\E\exp(|Y_z|/8)\le C$. Since $|a-b|\le d$,
\[
 e^{|Y_z-Y_w|/8}-1
 \le (d/a)^{1/4}+(d/b)^{1/4}.
\]
Cauchy--Schwarz bounds the expectation of the right side by $C\delta^{1/4}$. Consequently, for $D=Y_z-Y_w$ and every integer $p\ge2$,
\[
 \E|D-\E D|^p\le 2^p\,\E|D|^p\le C p!\,16^p\,\delta^{1/4}.
\]
Expanding the exponential series yields
$\log\E e^{s(L_z-L_w)}\le C n\delta^{1/4}s^2$ for $|s|\le 1/32$. Exponential Markov bounds with $s$ proportional to
$\min\{1,\sqrt{t/(n\delta^{1/4})}\}$, applied to both signs, give
\begin{equation}\label{bern}
 \Pr\!\left\{|L_z-L_w|>C\big(\sqrt{nt}\,\delta^{1/8}+t\big)\right\}\le 2e^{-t}
 \qquad(t>0).
\end{equation}
For $\delta=0$ the assertion is immediate. The same estimate holds for $|L_z|$ alone with $\delta=1$, by the corresponding moment bound for $Y_z$.

For each $0\le k\le K=\lceil\log_2(4en)\rceil$, take a Euclidean $2^{-k}$-net $N_k$ on the complex unit sphere with $|N_k|\le(1+2^{k+1})^{2r}$. Such a net is obtained from a maximal separated family by comparing volumes of disjoint balls of radius $2^{-k-1}$. For each $z\in N_k$, $k\ge1$, choose a parent $w\in N_{k-1}$ within $2^{1-k}$. Apply \eqref{bern} with $t=4r(k+2)$ to every parent pair and to the single vectors in $N_0$. The sum of failure probabilities is bounded by
$\sum_{k\ge0}2\exp((2\log2-4)r(k+2))<1$.
On the resulting event, summing along the parents gives
\[
 \max_{z\in N_K}|L_z|
 \le C\sum_{k=0}^K\left(\sqrt{nr(k+2)}\,2^{-k/8}+r(k+2)\right)
 \le C\big(\sqrt{nr}+r\log^2(2n)\big).
\]
There is no need for a continuity bound on the logarithm at zero. The homogeneous polynomial
$P(z)=\prod_i \sqrt r\,x_i^\top z$ has positive maximum modulus $M$ on the unit sphere. Its directional derivatives on the unit ball along unit vectors are at most $enM$ by the one-variable Cauchy estimate on a circle of radius $1/n$, since $(1+1/n)^n\le e$. Thus $\max_{N_K}|P|\ge3M/4$. Taking logs of the squared moduli proves \eqref{net}.

Let $A$ be the Gram matrix of this realization. The real spherical integral from Section~\ref{lower} gives $\sup_{\|z\|=1}\E Y_z=-\log g(m)$. Using \eqref{lo}, \eqref{net} and the radial formula for $\per A$, we obtain
\[
 \log\RR(A,A)\ge n\log g(m)
 -\log\binom{n+r-1}{r-1}
 - C\big(\sqrt{nr}+r\log^2(2n)\big).
\]
Now choose $m=\lfloor n^{1/3}\rfloor$. The bound
$\gamma-\log g(m)\le 1/m$ follows from $H_m-\log m\ge\gamma$.
The binomial logarithm is $O(r\log(2n))$, and each loss is at most $C n^{2/3}$. This proves the lower bound.
\end{proof}

\paragraph{Scope.}
Theorem~\ref{chainthm} leaves open the order of the deficit $\gamma n-\log S_\K(n)$ between $\sqrt{n\log(n+1)}$ and $n^{2/3}$. It also remains to identify the maximizing matrices at finite order.

\end{document}